\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Covering Radius to Within One for All Alphabet Sizes and Simple q-Ary Orthogonal Arrays},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf1}

\newcommand{\Bin}{\operatorname{Bin}}

\title[Covering Radius to Within One for All Alphabet Sizes]{Covering Radius to Within One for All Alphabet Sizes and Simple \texorpdfstring{$q$}{q}-Ary Orthogonal Arrays}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
For every alphabet size $q\ge3$ and all $0\le k\le N$, we give an explicit computable integer upper bound $B$ on the largest covering radius $R_q(N,k)$ of a $k$-wise uniform probability distribution on $\{0,\dots,q-1\}^N$, and prove $B-1\le R_q(N,k)\le B$ (sharpened to $M-\lceil\Lambda+0.588\rceil$ after exact high-strength reduction), with loss of one occurring infinitely often for both parities of $k$ at every $q\ge3$. In the linear-strength limit $k/N\to t$, this determines the exact piecewise asymptotic covering radius, switching at $t=2/q$ to $(1-2/q)(1-t)$. Moreover, for sufficiently large $N$ and $1\le k\le 10^{-5}N$ uniformly in $q\ge3$, we prove the existence of simple (distinct-row) $q$-ary orthogonal arrays of strength $k$ and every admissible size $D^{60}\le m\le q^{0.30N}$ ($q^k\mid m$) attaining covering radius at least $B-1$ (and $M-\lceil\Lambda+0.60\rceil$ when $l>0$), with no finite-field or linearity assumption.
\end{abstract}

\maketitle

\section{The bound}
Let $R_q(N,k)$ be the largest possible covering radius of the support
of a probability law on $\{0,\ldots,q-1\}^N$ whose marginal on any
$s\le k$ coordinates is uniform. The radius is the maximum over
centers of the minimum Hamming distance to a supported word.
Allow $0\le k\le N$. Put $p=1/q$, $\delta=1-2p$ and
$\sigma=\sqrt{p(1-p)}$.

Start at $(M,l)=(N,k)$. While $l>0$ and either $l$ is even or
$l\ge2\lceil pM\rceil-1$, subtract one from both entries.
If $l=0$ set $B=M$. Otherwise $l=2r+1$ and $r+1<pM$.
Use the symmetric tridiagonal matrix $J_{M,r}$ on $0,\ldots,r$ with
\[
  (J_{M,r})_{jj}=pM+\delta j,\qquad
  (J_{M,r})_{j,j+1}=\sigma\sqrt{(j+1)(M-j)} .
\]
Set $\Lambda=\lambda_{\max}(J_{M,r})$ and $B=M-\lceil\Lambda\rceil$.

\begin{theorem}\label{weighted}
For every $q\ge3$ and every $N,k$ as above,
\[
                     B-1\le R_q(N,k)\le B .
\]
If $l=0$ then $R_q(N,k)=B$. Otherwise the lower bound can be
replaced by $M-\lceil\Lambda+0.588\rceil$. For each fixed alphabet
the loss of one occurs infinitely often for both parities of $k$.
\end{theorem}
The matrix is computed after reduction. Comparing with the original
dimension alone would miss the high-strength branch in Section~6.

A simple orthogonal array of strength $k$ is a set of distinct
words whose uniform law satisfies the same marginal conditions.
Define $D=\sum_{i=0}^k\binom Ni(q-1)^i$.

\begin{theorem}\label{simple}
For sufficiently large $N$, uniformly in $q\ge3$ and
$1\le k\le10^{-5}N$, take any integer $m$ with
\[
      D^{60}\le m\le q^{0.30N},\qquad q^k\mid m .
\]
There is a simple orthogonal array of strength $k$ and size $m$
with covering radius at least $B-1$. If $l>0$ the lower bound may
be replaced by $M-\lceil\Lambda+0.60\rceil$.
\end{theorem}

For fixed $q$ and $k=o(N)$ this allows $\log m=O(k\log(N/k))$,
with the leading radius bound attained to within one. We impose no
additive structure on the rows.

\section{Matching a center}
Write $\Phi_b$ for expectation under $\Bin(b,p)$ and $\pi_b$
for its probabilities. Let $U(b,j)$ be the smallest integer $c$
such that a law on $0,\ldots,c$ matches $\Phi_b$ through degree
$j$. Then $R_q(N,k)=N-U(N,k)$. Indeed the number of matches with
a farthest center satisfies these moments by the coordinate
constraints. Conversely take the center to be zero. Conditional
on a match count $X$, choose a uniform subset of $X$ positions
to be zero and fill the others independently and uniformly with
nonzero symbols. A pattern with $a$ matches and $b$ specified
nonmatches has probability
\[
   \frac{\E[(X)_a(N-X)_b]}{(N)_{a+b}(q-1)^b}=q^{-a-b}
                 \quad(a+b\le k)
\]
by the matched moments. Here $(x)_s$ denotes the falling factorial.

We use the following grid criterion~\cite{I}. For $c\ge j$ a functional
on degree at most $j$ has a nonnegative representing measure on
$0,\ldots,c$ exactly when it is nonnegative on polynomials
nonnegative on that grid, by finite-dimensional separation.
Normalize such polynomials to have sum one on the grid.
Interpolation gives a compact polytope, whose vertices each have
$j$ distinct grid roots. Fewer would permit a nonzero two-sided
perturbation preserving both the roots and the sum. All the roots
are therefore simple.

Every interior run of roots has even length by the signs on its two
sides. Pairing consecutive roots leaves only possible unpaired
endpoints. Thus the tests, up to scale, are a product $P(X)P(X+1)$
of pairs of adjacent integer roots times one of $X,c-X$ in odd
degree or one of $1,X(c-X)$ in even degree. The pair product is
nonnegative on every integer.

\section{Exact reduction}
At a current length $b$ and positive strength $j$, the size-bias
identity
\[
           \Phi_b[X f(X)]=bp\,\Phi_{b-1}[f(1+X)]               \tag{1}
\]
implies $U(b,j)\ge1+U(b-1,j-1)$ by biasing and subtracting one.
Put $c=1+U(b-1,j-1)$. Positive falling factorial moments imply
$c\ge j$. For even $j$ the pair-only tests are globally nonnegative
on integers. A test $X(c-X)P(X)P(X+1)$ reduces by (1) to a
degree $j-1$ test nonnegative on $0,\ldots,c-1$. Thus equality
holds in every even step.

For odd $j\ge2\lceil bp\rceil-1$ let $\rho$ be a representing
probability for the shorter problem. The signed measure
\[
 \nu(x)=\frac{bp}{x}\rho(x-1)\ (1\le x\le c),\qquad
 \nu(0)=1-\sum_{x=1}^c\nu(x)                                  \tag{2}
\]
has the required moments. Only the sign at zero needs checking.
Let $a=\lceil bp\rceil$, and let $K_a$ be the degree-$a$ binomial
orthogonal polynomial. The ratio $K_a(1)/K_a(0)=1-a/(bp)$
follows by extracting coefficients of $z^a$ in
\[
 (1+z\sqrt{(1-p)/p})^x (1-z\sqrt{p/(1-p)})^{b-x}.
\]
Averaging a product at $z,w$ gives $(1+zw)^b$, proving orthogonality.
Thus there is a root $\tau\in(0,1]$. Put $P(X)=K_a(X)/(X-\tau)$.
Orthogonality yields
\[
 \Phi_b[(1-X)P(X)^2]=(1-\tau)\Phi_b[P^2]\ge0.                  \tag{3}
\]
The test has degree $2a-1\le j$ and is nonpositive on the positive
integers. As $P(0)\ne0$ this forces $\nu(0)\ge0$. This proves
exactness of every reduction, including equality at the threshold.

\section{An extra Bernoulli trial}
After the reduction, strength zero gives $R_q=M$ immediately.
Otherwise $l=2r+1$ and $pM>r+1$. The normalized coefficient
polynomials above are the elementary symmetric sums of the
centered, standardized Bernoulli variables divided by
$\sqrt{\binom bj}$ in degree $j$. Multiplication by the count has
matrix $J_{b,b}$, as follows by expanding the sum of those variables
and using $\xi_i^2=1+(\delta/\sigma)\xi_i$.
The test $(c-X)P(X)^2$ for $\deg P\le r$ requires $c\ge\Lambda$.
This proves the upper bound on the radius.

For the converse it is enough to bound the quotient for adjacent
pairs. Let $n=M+1$ and use the full orthonormal basis at length $n$.
Write $P=\sum_{j=0}^r v_j e_j$, extending $v$ by zeros. Put
\[
  J=J_{n,n},\qquad E=\operatorname{diag}(pn-j)_{j=0}^n,\qquad
  W=\delta J+E,\qquad \gamma=pn-r .
\]
Then $v^\top Wv\ge\gamma\|v\|^2$ since $J\succeq0$ and
$\gamma>1$. We claim
\begin{align}
 2\sigma^2 n\,\Phi_M[P(X)P(X+1)]&=v^\top Wv,\tag{4}\label{den}\\
 2\sigma^2 n\,\Phi_M[(X+1/2)P(X)P(X+1)]&=v^\top JWv.\tag{5}\label{num}
\end{align}
The intermediate index $r+1$ in the second product matters.

Indeed resampling a single Bernoulli coordinate and subtracting the
resulting conditional expectation from the identity gives an
operator that keeps a centered product if it contains that coordinate
and otherwise kills it. Summing over coordinates gives eigenvalue
$j$ on $e_j$. On functions of the count its action is
\[
 \mathcal Lf(y)=p(n-y)[f(y)-f(y+1)]
                  +(1-p)y[f(y)-f(y-1)] .
\]
Consequently $W$ represents
\[
   (\delta y+pn)f(y)-\mathcal Lf(y)
       =p(n-y)f(y+1)+(1-p)y f(y-1).
\]
Average the product with $P(y)$ and then with $yP(y)$, setting
$f=P$. Each directed edge has weight $\sigma^2 n\pi_M(x)$ for the
edge between $x$ and $x+1$, by the binomial mass formula. This
proves (\ref{den}) and (\ref{num}).

\section{The comparison}
By (1),
\[
  \frac{v^\top J^2v}{v^\top Jv}
     =1+\frac{\Phi_M[XP(X+1)^2]}{\Phi_M[P(X+1)^2]}
     \le 1+\Lambda
\]
for nonzero $v$. Also on this subspace $v^\top Jv\le
(\Lambda+1)\|v\|^2$. Condition on the last trial. Each shifted
polynomial still has degree at most $r$ and the extra trial
contributes at most one.

Put $z_j=\sqrt{pn-j}\,v_j$ for $j\le r$ and zero beyond. Set
$w_j=\sigma\sqrt{(j+1)(n-j)}$ and
$\eta=(\sqrt{\gamma+1}-\sqrt\gamma)^2$. Subtraction gives
\[
 v^\top JE v-z^\top Jz=
 \sum_{j=0}^{r-1} w_j
       \big(\sqrt{pn-j}-\sqrt{pn-j-1}\big)^2 v_j v_{j+1}.
\]
The squared differences are at most $\eta$. Discard negative terms
and use $4(ab)_+\le(a+b)^2$ to obtain
\[
 4\sum_{j=0}^{r-1}w_j(v_j v_{j+1})_+
 \le\sum_{j=0}^r\big(\sqrt{p(n-j)}\,v_j+
             \sqrt{(1-p)(j+1)}\,v_{j+1}\big)^2=v^\top Jv .
\]
Thus $v^\top JE v\le(\Lambda+1)v^\top E v+(\eta/4)v^\top Jv$.
Combining with the bound on $J^2$ gives by (\ref{den})--(\ref{num})
\[
 \frac{\Phi_M[XP(X)P(X+1)]}{\Phi_M[P(X)P(X+1)]}
   \le \Lambda+\frac12+\frac{\eta}{4\delta}<\Lambda+0.588.       \tag{6}
\]
Indeed $\gamma\ge1+2/q$. For $q=3,4$ insert this bound separately,
and for $q\ge5$ use $\gamma\ge1,\ \delta\ge3/5$.

Choose $c=\lceil\Lambda+0.588\rceil$. For $r\ge1$ the final two
indices give
\[
 \Lambda\ge pM+\delta(r-1/2)+\sigma\sqrt{r(M-r+1)}
          >(3-3p)r+1/2+p\ge 2r+1/2+p.
\]
For $r=0$, $\Lambda=pM>1$. Thus $c\ge l+1$. If $c>M$ the
unrestricted law suffices. Otherwise (6) and the grid criterion
give feasibility, since the tests with factor $X$ are nonnegative
at all nonnegative integers. This proves the bounds.

\section{Sharpness and the change at high strength}
Fix $q\ge3$ and take arbitrarily large integers $s\equiv-2\bmod q$.
Set $M=s((q-1)s+q-2)$. At $k=3,N=M$ the two eigenvalues are
\[
  \Lambda=\frac{M+(q-1)s+q-2}{q},\qquad
  \lambda_-=\frac{M-(q-1)s}{q}.
\]
The first is integral and the second is not, since their numerators
are $0$ and $-2$ modulo $q$. The polynomial
$(\Lambda-X)(X-\lambda_-)^2$ has zero binomial expectation by
orthogonality of the degree-two characteristic polynomial, which
follows from the three-term recurrence. It is nonnegative on the
grid through $\Lambda$ and its only integer zero is $\Lambda$.
A law on that grid would therefore have zero variance. Hence
$R_q=B-1$, also for $N=M+1,k=4$ by reduction. Taking $k=1$ gives
equality at $B$ whenever $N>q$ by the elementary mean condition.

\begin{corollary}
For fixed $q\ge3$ and $1\le k\le N$ with $k/N\to t$,
\[
 \lim_{N\to\infty}\frac{R_q(N,k)}N =
 \begin{cases}
  (\sqrt{(1-p)(1-t/2)}-\sqrt{pt/2})^2,&0\le t\le 2p,\\
  (1-2p)(1-t),&2p\le t\le1.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Put $d=N-k$. The residual strength is the largest positive odd
$l\le k$ satisfying $\delta l<2pd-1$, or zero if none exists.
This follows directly by removing even strengths and testing each
odd strength. In particular $M=d+l$. When $t<2p$ at most one
removal is required eventually. For $t>2p$, $M=d/\delta+O_q(1)$.
At equality $M=N-o(N)$.

For $M\to\infty$ and $r/M\to a\le p$ the row sums and the Rayleigh
quotient of a vector constant on the last $\lfloor\sqrt r\rfloor$
indices give
$\Lambda/M\to p+\delta a+2\sigma\sqrt{a(1-a)}$.
For bounded $r$ the diagonal and row sums alone suffice. Insert
$a=t/2$ in the first range and $a=p$ in the second when $t<1$.
At $t=1$ use $R_q\le N-k$, since any prescribed $k$ positions can
be matched. The two formulas coincide at $t=2p$.
\end{proof}

\section{Keeping mass on every permitted layer}
We now prove Theorem~\ref{simple}. We shall obtain enough positive
mass at each match count to convert the weighted law to a set.
Let the reduced cap be $\lceil\Lambda+0.60\rceil$ for $l>0$, or
one for $l=0$. Increase the cap by one at each inverse step.
Write $c$ for the current cap. Always $c\ge j+1$ at strength $j$
and $c\ge p b$ at current length $b$. At the original length
$c\le 0.4N$ for large $N$. Indeed $M\ge N-k$, and row sums give
$\Lambda\le pM+r+2\sigma\sqrt{rM}$. All intermediate caps are
less than their lengths. We use
\[
 q^k\le D\le(eN(q-1)/k)^k\le q^{0.001N}.                        \tag{7}
\]
The lower bound counts patterns on $k$ fixed positions. The upper
bound follows by evaluation of $(1+(q-1)x)^N$ at $x=k/(N(q-1))$
and $k/N\le10^{-5}$.

\begin{lemma}\label{mass}
At length $N$ there exists a moment law $\nu$ supported on
$0,\ldots,c$ with $\nu(x)\ge D^{-20}\pi_N(x)$ throughout this grid.
\end{lemma}
\begin{proof}
At the reduced length the assertion holds with factor $D^{-6}$.
For strength zero use the restricted binomial mass and add the
remaining mass anywhere on the grid. For positive strength subtract
$D^{-6}$ times the restricted binomial measure from the target
functional. The tests nonnegative on all integers in $[0,M]$
retain nonnegative expectation. For the other family, (6) gives
a margin at least $0.012\Phi_M[P(X)P(X+1)]$, at least
$0.012\|v\|^2/(2\sigma^2 n)$ by (\ref{den}).

To bound the cost of the subtraction, split the $n=M+1$ trials
according to their last bit. Thus
\[
 (1-p)\Phi_M[P(X)^2]+p\Phi_M[P(X+1)^2]=\|v\|^2.
\]
By Cauchy--Schwarz the absolute cost is at most
$D^{-6} M\|v\|^2/\sigma$, strictly smaller than the margin by
(7) and $D\ge N+1$ for large $N$. The grid criterion gives the
nonnegative remainder. Restore the subtracted mass.

Suppose the previous law dominates $\alpha$ times the restricted
binomial measure. For an even step at length $b$ subtract $\alpha$
times the restricted binomial target. The pair-only tests retain
nonnegative expectation, and (1) reduces the remaining tests to
the preceding nonnegative remainder, just as in Section 3.
Thus the factor is preserved.

For odd $j=2s+1$ use (2). The bound on positive atoms follows
termwise. If $s+1>bp$, take $a=\lfloor bp\rfloor+1$ in (3).
The first root satisfies $\tau\le bp/a$. To see this, the roots
of $K_a$ are real, simple and positive, by the irreducible
tridiagonal recurrence and positive definiteness on degrees
below $a$. Two consecutive roots strictly enclose a support integer,
since otherwise multiplying $K_a$ by its quotient by the two linear
factors would contradict orthogonality. Hence all roots other than
$\tau$ exceed one, and
\[
  \frac a{bp}-1=\left|\frac{K_a(1)}{K_a(0)}\right|
          \le(1-\tau)/\tau .
\]
By (3), $\nu(0)\ge (1-\tau)\pi_b(0)\ge\pi_b(0)/(qa)$,
sufficient for any $\alpha\le D^{-6}$.

The only other odd case is $s+1=bp$. This occurs at most once,
since at consecutive odd steps in the ascent $s+1-bp$ increases
by $1-2p$. Now $\tau=1$ in (3), so
\[
  \nu(0)P(0)^2=\sum_{x=2}^c (x-1)\nu(x)P(x)^2 .
\]
Interpolate $P$ of degree $s$ at $2,\ldots,s+2$, all permitted.
The absolute coefficients at zero are $(x-1)\binom{s+2}{x}$ for
these nodes, with sum at most $(s+2)2^{s+2}\le D^3$ for large $N$.
At one node $|P(x)|\ge D^{-3}|P(0)|$.
Also $\pi_b(x)/\pi_b(0)=\binom bx(q-1)^{-x}\ge D^{-2}$ since
$x\le k+1$ and $D\ge q^k$. This costs at most a factor $D^8$.
The resulting $D^{-14}$ bound implies the stated weaker one.
\end{proof}

\section{Turning the layer law into a set}
Use the uniform lift within each layer from Section 2, calling the
resulting probability $\mu$. Write $\Omega$ for words with at most
$c$ zeroes. Then
\[
  \mu(x)\ge D^{-20} q^{-N}\ (x\in\Omega),\qquad
  \max_x\mu(x)\le(q-1)^{-0.6N}\le q^{-0.37N}.                    \tag{8}
\]
Indeed each permitted layer contains at least $(q-1)^{N-c}$ words,
and $(q-1)^{100}\ge q^{62}$ for $q\ge3$ (check at three and
differentiate the logarithm).

\paragraph{Choice of coordinates.}
Choose a real orthonormal basis for functions on the uniform alphabet
starting with $1$. Write $V(x)$ for the $D$ tensor products with at
most $k$ nonconstant factors, including the constant first.
Their squared values sum to $D$ at each word, since the nonconstant
squares at one position sum to $q-1$ by orthogonality.
Another basis of the same space is
\[
 f_{S,a}(x)=\prod_{i\in S}(\ind_{\{x_i=a_i\}}-1/q),\qquad
 |S|\le k,\quad a_i\in\{0,\ldots,q-1\}\setminus\{1\}.
\]
The centered indicators omitting one symbol are a basis of the
mean-zero functions. Each $f_{S,a}$ has magnitude at most one.

\paragraph{A lower bound for the Gram matrix.}
For a real unit vector $b$, $g=b^\top V$ has uniform mean square one.
Around any word $y$, expand in products of replacement indicators
$\ind_{\{x_i=z_i\}}$ with $z_i\ne y_i$. There are at most $D$
coefficients since at most $k$ coordinates occur in a product.
By inclusion and exclusion each coefficient is an alternating sum
of at most $2^k$ evaluations within Hamming distance $k$ of $y$.
As $\max|g|\ge1$, each such ball contains a witness with
$|g|\ge D^{-2}$.

Let $d=\lfloor N/q\rfloor$ and $t=\min(d,k)$. The layer of $d$
matches is a mode under the uniform law, with size at least
$q^N/(N+1)$. The ratio of its size to the size at $d-t$ is
$\binom{N-d+t}{t}/(\binom dt(q-1)^t)\le D$.
Use all the latter words as centers. The resulting balls are in
$\Omega$ since $d-t+k\le c$. Each witness is counted at most $D$
times. Thus there are at least $q^N/D^3$ witnesses and
\[
                  \E_\mu VV^\top\succeq D^{-27} I               \tag{9}
\]
by (8).

\paragraph{Reserving disjoint cubes.}
For each $(S,a)$, including the empty assignment, and each sign
$\epsilon\in\{+1,-1\}$, independently propose an ordered list of
$D^{10}$ cubes. Draw each base $y$ from $\mu$ conditional on all
positions in $S$ being zero. In the cube, positions outside $S$
are fixed at $y$, and each position $i$ inside varies over
$\{1,a_i\}$. Every vertex is permitted since the base has the
maximum possible number of matches on $S$.

Two cubes intersect with probability at most
$2^k q^k\max_x\mu(x)$. Indeed conditional on the first cube,
each vertex allows at most one base for the second cube, of
conditional mass at most $q^k\max\mu$. The union bound over
all pairs is at most $4D^{24}q^{-0.37N}=o(1)$ by (7).

For $S\subsetneq T$ with $|T|\le k$ and $b|_S=a$, every
$f_{T\setminus S,b|_{T\setminus S}}(y)$ has conditional mean
zero by $k$-wise uniformity. On each proposed list, require all
prefix sums of each such function to have absolute value at most
$D^6$. Each failure probability is at most $2\exp(-D^2/2)$ by
Hoeffding's inequality. There are at most $2D^{12}$ comparisons,
so fix proposals satisfying these bounds and disjointness.
Let $W$ be their union, $|W|\le 2D^{12}$.

On each cube write $h(x)=\prod_{i\in S}
(\ind_{\{x_i=a_i\}}-\ind_{\{x_i=1\}})$. Initially include vertices
where $h=-\epsilon$. Switching to $h=\epsilon$ changes the sum
of $f_{T,b}$ by zero unless $S\subseteq T$ and $b|_S=a$, in
which case the change is
\[
            \epsilon f_{T\setminus S,b|_{T\setminus S}}(y).      \tag{10}
\]
Indeed the change is the sum of $\epsilon h f_{T,b}$ over the
cube. Taking the two-point difference on each free coordinate
proves the formula. For $S=\varnothing$ the two choices are the
empty set and a singleton.

\paragraph{Feasibility.}
After deleting $W$, the matrix $G=\sum_{x\notin W}\mu(x)V(x)V(x)^\top$
has inverse norm at most $2D^{27}$ by (9), because the lost norm
is at most $2D^{13}q^{-0.37N}=o(D^{-27})$. Start with inclusion
weights $m\mu(x)$, which meet all $D$ targets. These weights are
at most $q^{-0.07N}$.

Fix the cube choices and write $e$ for the resulting excess of
the vector sum of $V$ over $(m,0,\ldots,0)$. Its norm is at most
$2D^{12}\sqrt D$. On the rest of $\Omega$ use inclusion weights
\[
             \mu(x)\big(m-V(x)^\top G^{-1}e\big).
\]
The total correction is $-e$. Its size inside the parentheses is
bounded by $4D^{40}=o(m)$, so all weights lie in $[0,1]$.
This proves fractional feasibility with the cube choices fixed.

\paragraph{Exact integer correction.}
At a vertex of the resulting feasible polytope at most $D$ weights
are fractional. Otherwise the corresponding vectors admit a
dependence giving a two-sided perturbation. Round to either zero or
one. Every $f_{T,b}$ sum is within $D$ of its target.

Proceed by increasing $|S|$, correcting the empty assignment first.
The error at $(S,a)$ is an integer whenever it is reached. Indeed
the product of the uncentered indicators for that assignment expands
into $f_{S,a}$ plus terms on proper subsets, whose sums are already
correct. Thus the current error equals the integer pattern count
minus $m/q^{|S|}$, an integer since $q^k\mid m$.

Switch a prefix of the list of the proper sign with length equal
to the absolute error. By (10) this fixes the sum and preserves
every earlier constraint. A pending $(T,b)$ has only one relevant
assignment per proper subset and each contributes at most $D^6$
by the prefix bound. The error is at most $D+2^k D^6<D^{10}$,
so the procedure never exhausts a list. The result is a subset
of $\Omega$ of exactly $m$ distinct words. The basis property
gives every marginal through order $k$, proving Theorem~\ref{simple}.

\section{Interpretation}
In the high-strength branch of Corollary 3 the exact reduction,
rather than the Jacobi matrix at the original length, determines
the leading constant. For example $q=3$ and $k/N\to 4/5$ give
limiting radius fraction $1/15$ for unrestricted laws. This last
example lies outside the simple-array theorem.

For the prescribed-size assertion, choosing the least multiple of
$q^k$ at least $D^{60}$ is permitted by (7). For fixed $q$ and
$k\ge2$ its logarithm is within a constant factor of that required
by orthogonality of all products of degree at most $\lfloor k/2\rfloor$,
whose restrictions to the array are orthonormal. No assertion
about minimal cardinality or linear codes follows.

\section{Context and checks}
The squared-polynomial bound and its relation to the smallest
Krawtchouk zero for distance are classical~\cite{B,D}. The dual
description by integer roots is the finite grid criterion~\cite{I}.
The obstruction to avoiding the match count zero is closely related
to the one-coordinate problem studied in~\cite{G}. Here a polynomial
detecting that atom also certifies the sign of a proposed inverse
size bias. This is what makes the shortening an equality even
when the only initial information concerns moments.

The size comparison for unrestrained orthogonal arrays is discussed
in~\cite{K}. The support constraint is essential here. We have to keep
all vertices of every correction cube outside a ball. Conditioning
the free coordinates to match the center before choosing each base
guarantees this, while preserving the moments needed on the remaining
coordinates. The construction is an existence argument.

The proof above and the author's companion papers for $q=2$ use different matrix bounds.
Equation (6) requires $\delta>0$. In particular the coefficient
$1/(4\delta)$ cannot be used at $q=2$. Conversely the proof for
binary simple arrays corrects parity by Walsh characters, whereas
the centered indicators in (10) work over any alphabet with no
field structure. The supplied checks use exact arithmetic on small
instances, separately testing the size-bias rule, the bounds and the
effect of a switch. They do not prove the asymptotic existence of
the required disjoint systems.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.


\begin{thebibliography}{9}
\bibitem{B} L. Bazzi, \textit{On the tightness of Tiet\"av\"ainen's
bound for distributions with limited independence},
\href{https://arxiv.org/abs/1707.00552}{arXiv:1707.00552}, Section 10.
\bibitem{I} M. Infusino, T. Kuna, J. L. Lebowitz and E. R. Speer,
\textit{The truncated moment problem on $\mathbb N_0$},
\href{https://arxiv.org/abs/1504.02989}{arXiv:1504.02989}, Theorem 2.2.
\bibitem{G} I. Benjamini, O. Gurel-Gurevich and R. Peled,
\textit{On $k$-wise independent distributions and Boolean functions},
\href{https://arxiv.org/abs/1201.3261}{arXiv:1201.3261}, Theorem 27.
\bibitem{K} G. Kuperberg, S. Lovett and R. Peled,
\textit{Probabilistic existence of regular combinatorial structures},
\href{https://arxiv.org/abs/1302.4295}{arXiv:1302.4295}, Section 1.
\bibitem{D} P. Boyvalenkov and D. Danev, \textit{Linear programming
bounds}, \href{https://arxiv.org/abs/1903.02255}{arXiv:1903.02255},
Theorem 3.28.
\end{thebibliography}
\end{document}